\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=26mm,vmargin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ZZ}{\mathbb Z}

\newcommand{\LL}{\mathcal L}

\newcommand{\X}{\mathcal X}
\newcommand{\K}{\mathcal K}

\newcommand{\sx}{\mathsf S}
\title{Uniform interior for inverse Stieltjes ratios\\at variable geometric levels}
\author{An Ju}
\date{January 3, 2027\\\small AI-generated research manuscript; independently AI-checked, not human peer-reviewed}
\begin{document}
\maketitle
\begin{abstract}
Raising all inverse ratios to any fixed power greater than one
creates a uniform margin of exact feasibility. Even unrelated
local models suffice: if each window is close to a powered
admissible window, the entire array is admissible without
changing a single entry. We allow simultaneous variation of
the level multipliers in any compact subinterval of $(1,\infty)$.
The key is a bounded right inverse for normalized samples of
fractionally smoothed Stieltjes transforms. It uses a signed
density localized separately for each source pole. We obtain
a radial uniform conjugacy in the supremum metric, compatible
cubes of periodic points, and nested mixing shifts of finite
type inside the ratio system that approximate all invariant
laws with convergence of entropy.
\end{abstract}

\section{Exact admission after compression}
Fix $1<b\le B<\infty$ and $J=[b,B]$. Let
$\lambda\in J^\ZZ$, $Y_0=1$ and $Y_{i+1}=\lambda_iY_i$ for
$i\in\ZZ$. Use transforms
\[
 H_\nu(s)=\int_{[0,\infty)}\frac{d\nu(y)}{s+y}\quad(s>0)
\]
of positive measures with $0<H_\nu(1)<\infty$.
Start with positive finite sums of poles $c/(s+y)$, $y\ge0$,
including a pole at zero. At the unique nodes
$H_\nu(s_i)=Y_i$ record the ratios $u_i=s_{i+1}/s_i$.
Since $sH_\nu(s)$ is nondecreasing, $0<u_i\le1/\lambda_i$.

In $\X=(J\times[0,1])^\ZZ$ let $\K$ be the product closure of
all these arrays $(\lambda,u)$, varying both parameters and
measures. It is invariant under the bilateral shift $\sx$:
rescale the mass to reset the initial level. If $J=\{\beta\}$,
the ratio space is $T_\beta$ of \cite{WS}. The constant
fiber of a larger $J$ is the same: in a convergent sequence
of finite-pole models, reset each finite window to initial
level one. Replacing the nearby level products by $\beta^j$
changes the ratios there by $o(1)$ by the two-level bound of
\cite[Lemma 2.1]{RS}, since each limiting level gap is positive.
Write
\[
     P_p(\lambda,u)=(\lambda,u^p),\qquad
     \K_p=P_p\K \quad(p>0),
\]
using coordinatewise powers, and write $\LL_L(E)$ for the
length-$L$ language of $E$. Use the maximum norm on words,
including both coordinates.

\begin{theorem}[Uniform inner window test]\label{thm:main}
For every $p>1$ there are $L\ge1$ and $\delta>0$, depending
only on $b,B,p$, with the following property. If every
length-$L$ word of $(\lambda,v)\in\X$ is at distance less
than $\delta$ from $\LL_L(\K_p)$, then $(\lambda,v)\in\K$.
In fact a uniform open sup ball around the array, relative
to $\X$, lies in $\K$ if the window errors are at most
$\delta/2$. No positive lower bound on the ratios is required.

For strictly positive ratios satisfying the strict window
test there is an exact realizing transform, normalized by
$s_0=1$, with a strictly positive smooth density on $(0,\infty)$.
It can be selected continuously in the product topology
with values in locally uniform convergence of transforms,
and equivariantly with the normalization
\begin{equation}\label{eq:shift}
    F_{\sx(\lambda,v)}(s)=F_{(\lambda,v)}(v_0s)/\lambda_0 .
\end{equation}
\end{theorem}

The test is sufficient, not a finite characterization.
At constant multipliers no fixed length detects membership
\cite[Proposition 5.1]{WS}. The continuous repair in that
paper changes entries. Here the array passing the test is
itself feasible; the change is to the measure, and the local
models need not match. Zero ratios are admitted by closure
only. Section~\ref{sec:radial} identifies the entire relative
sup interior and constructs a uniform conjugacy which is
Borel but not continuous for the product topology.

For background on Stieltjes transforms see \cite{KP}. We use
the classical fractional resolvent formula, recalled below;
mere closure under powers does not give a margin independent
of dimension or of small ratios. Our additional ingredient
is simultaneous correction at every prescribed node. In the
dynamical application, compare the finite-alphabet Markov
approximations in the $\bar d$ setting of \cite{KKK}. Our
models are \emph{subsets}, use varying finite alphabets and
control real coordinate error at every time, not the frequency
of unequal symbols.

\section{Fractional smoothing and two step profiles}
For $0<a<1$, $F(s)=H_\nu(s^a)$ is itself a Stieltjes transform,
with density $m(r)=\int m_y(r)\,d\nu(y)$, where
\begin{equation}\label{eq:density}
 m_y(r)=\frac{\sin(\pi a)}{\pi}
          \frac{r^a}{r^{2a}+2y\cos(\pi a)r^a+y^2},\qquad r>0 .
\end{equation}
Indeed apply the Cauchy integral formula to $(z^a+y)^{-1}$
on the principal slit plane. For fixed positive evaluation
point the outer and inner circles contribute $O(R^{-a})$
and $O(\epsilon^{1-a})$, including $y=0$; the negative
imaginary part on the upper bank at $-r$, divided by $\pi$,
is \eqref{eq:density}. The banks give
$\int_0^\infty m_y(r)/(s+r)\,dr$; integrate by Tonelli.
The density is strictly positive and smooth: on compact
positive $r$-intervals the denominator is comparable to
$(1+y)^2$ and all fixed $r$-derivatives of the kernel
are $O((1+y)^{-2})$ there.

Any such transform with all levels attained gives an array
in $\K$. On finitely many strict brackets for its nodes,
discretize the finite measure $d\mu(r)/(1+r)$ of its
Stieltjes representation against $(1+r)/(s+r)$ and add
a sufficiently small pole at zero. Hence $\K_p\subseteq\K$
for $p>1$, by applying the formula with $a=1/p$ to finite
sums, then taking closure. Also $\K_p\subseteq\K_q$ when
$p>q>0$.

\begin{lemma}[Step profiles]\label{lem:profiles}
Given $0<c<d$ and $\eta>0$, there is a real signed
$f\in C_c^\infty(1,2)$ such that
\[
 \left|\int_1^2\frac{f(t)}{x+t}\,dt-\mathbf1_{\{x\le c\}}\right|
       \le\frac{\eta}{1+x},\qquad x\in[0,c]\cup[d,\infty).
\]
\end{lemma}
\begin{proof}
Set $z=1/(1+x)$. After multiplication by $1+x$ the desired
function equals $1/z$ on $z\ge1/(1+c)$ and zero on
$z\le1/(1+d)$. Interpolate continuously across the gap and
approximate uniformly by a polynomial on $[0,1]$. The weighted
kernels are $1/(1+(t-1)z)$. Their span for $1\le t<2$
approximates every monomial: the identity
\[
 \sum_{j=0}^k(-1)^j\binom kj\frac1{X+jh}
     =\frac{k!h^k}{\prod_{j=0}^k(X+jh)}
\]
follows by differencing in $X$. Use $X=1+x$, multiply by
$X/(k!h^k)$ and let $h\downarrow0$; the result
$z^k/\prod_{j=0}^k(1+jhz)$ converges uniformly to $z^k$.
Finally approximate each of finitely many point masses by
smooth bumps inside $(1,2)$, using joint continuity of the
weighted kernels on the compact rectangle.
\end{proof}

\section{Uniform correction of prescribed samples}
Let $S_0=1$ and $S_i>0$ for all $i\in\ZZ$. Suppose for
some $0<\sigma<1$ that
\begin{equation}\label{eq:reserve}
                \lambda_i S_{i+1}/S_i\le\sigma .
\end{equation}
Put $\rho=\sigma/b<1$. Consider $F(s)=H_\nu(s^a)$ as above.
Fix $0<e_0<(b-1)/(2(b+1))$ and suppose
\[
                \sup_j |F(S_j)/Y_j-1|\le e_0 .
\]
In particular the level jumps $D_i=F(S_i)-F(S_{i-1})$
are at least $(1-e_0-(1+e_0)/b)Y_i$.

\begin{lemma}[One pole at one jump]\label{lem:jump}
Fix $i$. Set $U=S_i^a$, $V=S_{i-1}^a$ and for $y\ge0$ put
\[
 \Delta_y=\frac1{U+y}-\frac1{V+y},\qquad
              l_y=\big(\min(V,\max(U,y))\big)^{1/a}.
\]
For $l_y\le r\le2l_y$,
\[
                    m_y(r)\ge \frac{\sin(\pi a)}{9\pi}\Delta_y .
\]
\end{lemma}
\begin{proof}
Write $X=r^a$. The density without its sine factor is
at least $X/(X+y)^2$. If $y\le V$, then $X+y\le3X$ and
$X+y\le3(U+y)$, while $\Delta_y\le1/(U+y)$.
If $y\ge V$, then $V-U\le X$ and
$X+y\le3\min(U+y,V+y)$. Both give the bound.
\end{proof}

Define the normalized sampling operator
\[
       (Tg)_j=Y_j^{-1}\int_0^\infty\frac{g(r)m(r)}{S_j+r}\,dr.
\]
It maps bounded measurable functions to $\ell^\infty(\ZZ)$
with norm at most $1+e_0$.

\begin{lemma}[Localized columns]\label{lem:gap}
For each $\eta>0$ there are real smooth $g_i$ supported in
$[S_i,2S_{i-1}]$, uniformly bounded by a constant depending
only on $a,b,B,\sigma,e_0,\eta$, with
\[
 \left|(Tg_i)_j-\frac{Y_i}{Y_j}\mathbf1_{\{j\ge i\}}\right|
 \le\begin{cases}
     \eta b^{i-j},&j\ge i,\\
     \eta B\sigma^{i-j-1},&j<i .
     \end{cases}
\]
\end{lemma}
\begin{proof}
For each $y$ we need a profile on the scale $l=l_y$
whose response at $x=S_j/l$ approximates the desired step.
Indeed if $l^2\le S_i S_{i-1}$ then $x\le1$ for $j\ge i$
and $x\ge\rho^{-1/2}$ otherwise. In the other case $x\le
\rho^{1/2}$ for $j\ge i$ and $x\ge1$ otherwise.
These two gaps suffice for a measurable choice.

To make the choice continuous put
$z=\log(l/S_i)/\log(S_{i-1}/S_i)$. For $z\le2/3$ use the
gap $(1,\rho^{-1/3})$ and for $z\ge1/3$ use
$(\rho^{1/3},1)$. Both work on their overlap by the same
scale comparison. Take profiles from Lemma~\ref{lem:profiles}
for these two gaps with the same $\eta$. Use the first for
$z\le1/3$, the second for $z\ge2/3$ and interpolate linearly
between them in between. Denote the result by $f_{i,y}$.

Define $g_i$ by the signed density
\begin{equation}\label{eq:column}
     g_i(r)m(r)=\frac{Y_i}{D_i}
            \int\Delta_y f_{i,y}(r/l_y)\,d\nu(y) .
\end{equation}
Here $\int\Delta_y\,d\nu=D_i$. Thus differentiation in $r$
is valid at each fixed $i$ since $l_y\ge S_i$ and the
profiles have uniform derivative bounds at each order.
Lemma~\ref{lem:jump} applied on each active scale gives the
uniform bound on $g_i$, even when the nodes have arbitrarily
large gaps.

Change variables $r=l_y t$ in the sample of each term.
Absolute integrability follows from the same domination
with absolute profile values. For $j\ge i$ the error is at
most $\eta Y_i/Y_j$. For $j<i$ it is at most
\[
 \eta\frac{Y_i}{Y_j}\frac{S_{i-1}}{S_j}
      =\eta\lambda_{i-1}\prod_{k=j}^{i-2}
             \frac{\lambda_k S_{k+1}}{S_k}
      \le\eta B\sigma^{i-j-1},
\]
as required.
\end{proof}

\begin{theorem}[Bounded right inverse]\label{thm:inverse}
Under the stated hypotheses $T$ has a bounded linear right
inverse taking values in bounded smooth functions, with sup
norm bound depending only on $a,b,B,\sigma,e_0$.
Consequently for a sufficiently small uniform relative error
$\epsilon>0$ in place of $e_0$, a smooth density between
$m/2$ and $3m/2$ realizes all $Y_i$ at the prescribed $S_i$.
\end{theorem}
\begin{proof}
For $c\in\ell^\infty(\ZZ)$ set $Gc=\sum_i c_i g_i$.
The supports have bounded multiplicity: if indices $i<k$
meet at a point, then $S_i\le2S_{k-1}\le2\rho^{k-1-i}S_i$.
The sum is locally finite on $(0,\infty)$, and $G$ is bounded
in sup norm. The sum may be sampled term by term by absolute
domination. Compare $TG$ with
\[
  (Ac)_j=\sum_{i\le j}(Y_i/Y_j)c_i,\qquad
             (Dh)_j=h_j-h_{j-1}/\lambda_{j-1}.
\]
The geometric series converges absolutely, and telescoping
gives $AD=DA=I$. By the row sums in Lemma~\ref{lem:gap},
\[
    \|TG-A\|\le\eta\left(\frac{b}{b-1}+\frac{B}{1-\sigma}\right),
    \qquad \|D\|\le1+1/b .
\]
One can also bound both tails with common ratio
$\max(1/b,\sigma)$. Choose $\eta$ so the product of the
displayed bounds is less than $1/2$. With $E=I-TGD$ the
required right inverse is
\[
                    Q=GD\sum_{k=0}^\infty E^k .
\]
Indeed the series acts first on the coefficient space, so
smoothness follows from local finiteness, not from convergence
of derivatives of the series. Taking
$g=Q(\mathbf1-T\mathbf1)$ gives $\|g\|_\infty\le1/2$ if
$\epsilon\le e_0$ is sufficiently small. Use $(1+g)m$.
\end{proof}

\paragraph{Continuity of the correction.}
Keep $a,b,B,\sigma,e_0$ and the profiles fixed.
Suppose the data vary in a metrizable parameter space, with
$S_i,\lambda_i$ continuous for each $i$ and $d\nu(y)/(1+y)$
weakly continuous on $[0,\infty]$, with no mass at infinity.
Then the corrected transform varies locally uniformly.
Here are details needed for this assertion.
The kernels in \eqref{eq:density} and \eqref{eq:column},
multiplied by $1+y$, are jointly continuous including at
infinity (value zero), locally for $r>0$ and fixed $i$.
Likewise $F(S_j)$ varies continuously. The column integrals
therefore vary continuously at each pair of indices since
their supports stay locally in a compact subinterval of
$(0,\infty)$. The geometric row bounds imply that $TG$
preserves coordinatewise continuity of uniformly bounded
input families, as does $D$. The Neumann series converges
uniformly on bounded sets. Hence the correction coefficients
are continuous at each index. The supports are locally finite
also in the parameters, by $S_0=1$ and $S_{i+1}\le\rho S_i$.
It follows that the corrected densities vary locally uniformly
on positive compact intervals.
For a convergent parameter sequence the densities $m$ converge
pointwise and their integrals against $(1+r)^{-1}$ converge
by continuity of $F(1)$. They therefore converge in that
weighted $L^1$ norm, by applying dominated convergence to
the minimum with the limiting density. This controls both
tails also for the corrected densities by domination and gives
the claimed locally uniform convergence of transforms.

\section{Approximate levels on the input's own scales}
This is where a fixed-window hypothesis enters. We adapt
the mass balance of \cite[Sections 2--4]{WS} to varying
multipliers, with constant window lengths and no floor on
positive input ratios.

\begin{lemma}\label{lem:fit}
Fix $q>1$. Given $\epsilon>0$ there exist $L\ge1$ and
$\delta>0$ such that if every length-$L$ word of
$(\lambda,w)\in\X$ is within $\delta$ of $\LL_L(\K_q)$ and
$w_i>0$ for all $i$, the nodes $W_0=1$, $W_{i+1}=w_i W_i$
admit a transform $H_\nu$ with
\[
                  |H_\nu(W_i)/Y_i-1|\le\epsilon\quad(i\in\ZZ).
\]
We may ensure $\lambda_i w_i\le\tau<1$ for a fixed $\tau$
and choose $d\nu/(1+y)$ weakly continuously as above. On
shifting the input the measure is pushed by $y\mapsto y/W_1$
and multiplied by $1/(Y_1 W_1)$.
\end{lemma}
\begin{proof}
Since $\lambda_i u_i^q\le b^{1-q}$ on the powered model,
choose $\tau\in(b^{1-q},1)$ and take $\delta$ small enough.
On each window $[j,j+L)$ find exact finite-pole data with
multipliers $\lambda'_k$ and ratios $u'_k$ within $2\delta$
of the input there. This is possible by $\K_q\subset\K$.
Normalize the first node and level to one. For
$D=\sqrt{3\delta}\le1$, transport the ratios one at a time
as in \cite[Lemma 2.1]{WS}. For explicitness, at a cut $k$
normalize the current node to one, and write $u=u'_k$,
$v=w_k$. Multiply subsequent nodes by $v/u$. Each pole of
location $r$ and mass $m$ has both multiplied by
\[
                     c=1+\frac{v-u}{\max(u,Dr)}>0 .
\]
On later nodes the relative change is at most $D$ (exact
if $Dr\le u$, otherwise $r\ge u/D$ and $cr\ge v/D$).
At a preceding or current node $t\ge1$ the absolute change
is at most $2D H(u)/t$ for the current transform $H$, by
$|c-1|\le2D/(u+r)$. In these units $t\ge1$, and the ratio
of the target level at $k+1$ to any preceding target in the
window is at most $B^L$. Thus one plus the maximum relative
error against the old targets grows by a factor at most
$1+2DB^L$ per step. Undo the argument normalization each
time. Relative to the desired multipliers, one plus the error
is bounded at the end by
\[
                    (1+2DB^L)^L(1+2\delta/b)^L
\]
by comparing the products of multipliers in both directions.
For each fixed $L$ this tends to one. In particular we can
fit the $L+1$ levels with relative error less than any
specified $\theta\in(0,1/4)$, taking $\delta$ sufficiently
small. We choose $L$ before $\delta$.

Choose such local fits continuously on the space of eligible
positive words, with first node and level normalized to one.
Each strict fit works on a relative neighborhood, so a locally
finite continuous partition of unity on this metric word
space mixes the fits, preserving the bound. Use the same
rule at every start. Scale the locations by $W_j$ and the
masses by $Z_j=Y_j W_j$ so that the resulting local measure
$\mu_j$ satisfies, for $K_i(y)=W_i/(W_i+y)$,
\[
   \left|\int K_i\,d\mu_j-Z_i\right|\le\theta Z_i
                      \quad(j\le i\le j+L).
\]

Write $k=j+L$. Form the shell $(K_j-K_k)\mu_j$, reduce
its mass proportionally if above $D_j=Z_j-Z_k$, or add
the shortfall at $W_j$ otherwise. Move locations above
$W_j$ down to $W_j$. Call the resulting measure $\nu_j$.
This is the continuous operation of \cite[Lemma 3.1]{WS}.
Its ideal sample is $P_j(i)=Z_{\max(i,j)}-Z_{\max(i,k)}$.
The bound, divided by $Z_i$, is
\begin{equation}\label{eq:shell}
 \frac{|\int K_i\,d\nu_j-P_j(i)|}{Z_i}
 \le 15\theta\mathbf1_{\{j\le i<k\}}
                  +5(b^{-|i-j|}+b^{-|i-k|}).
\end{equation}
Indeed the proof there uses only monotonicity of $Z$ and,
for $h\le l$, $Y_h/Y_l\le b^{h-l}$ and
$W_l/W_h\le b^{h-l}$. To see the interior estimate, the raw
kernel discrepancy from $K_i-K_k$ is
$(1-K_i)K_k-K_i(1-K_j)$, with terms bounded by
$(W_k/W_i)K_i$ and $(W_i/W_j)K_j$. The mass error is at
most $2\theta Z_j$; if the raw mass $d$ exceeds $D_j$ use
$Z_j\le d+Z_i$ and the raw sample $\le\min(d,(1+\theta)Z_i)$
to bound the shrinkage. Filling and clipping cost at most
$(2\theta+1)Z_j W_i/W_j$ at $i\ge j$. At $i\ge k$ use
$K_i(1-K_k)\le(W_i/W_k)K_k$ instead. At $i<j$ use final
support and mass to bound the deficit by $D_j W_j/W_i$.

Set $\nu=L^{-1}\sum_{j\in\ZZ}\nu_j$. Each difference
$Z_h-Z_{h+1}$ for $h\ge i$ occurs in exactly $L$ of the
$P_j(i)$, and $Z_h\to0$ as $h\to+\infty$ by $\tau<1$.
Thus $L^{-1}\sum_j P_j(i)=Z_i$. Summing \eqref{eq:shell}
gives relative error at most
$15\theta+20b/((b-1)L)$. Choose $\theta$ small and $L$ large
to meet the given tolerance. At $i=0$, the positive tail
of $\int K_0\,d\nu_j$ is bounded by $Z_j\le\tau^j$ for
$j>0$; the negative tail is uniformly summable by
\eqref{eq:shell}. This gives finiteness and weak continuity
of the weighted measure by uniform truncation. The scaling
rule follows from using only normalized words and the
covariance of the shell operation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose $1/p<a<1$ and set $q=pa>1$, leaving a strict
margin for both steps. Apply Lemma~\ref{lem:fit} with $q$
and $\tau\in(b^{1-q},1)$, choosing the accuracy required by
Theorem~\ref{thm:inverse} with $\sigma=\tau$. By uniform
continuity of the scalar power $v\mapsto v^a$, a sufficiently
small window tolerance for $\K_p$ gives the required window
tolerance for $\K_q$ at $w_i=v_i^a$.

For positive $v$ use $S_0=1$, $S_{i+1}=v_iS_i$. Then
$W_i=S_i^a$, and $\lambda_i v_i\le\lambda_i w_i\le\tau$.
By the two results just quoted the approximate transform
$H_\nu(s^a)$ admits the positive smooth correction giving
all the desired levels exactly. Its ratios are $v$ and
the strict-bracket argument gives membership in $\K$.

The continuity assertions combine directly. For equivariance,
under the shift the approximate transform becomes
$H_\nu((v_0s)^a)/Y_1$ by the scaling rule of Lemma~\ref{lem:fit}.
The new source pole $y/W_1$ at index $i$ has location scale
$l_y/v_0$ compared with the old index $i+1$, and the
interpolation parameter $z$ in Lemma~\ref{lem:gap} is
unchanged. Both $m$ and the signed densities in
\eqref{eq:column} transform by evaluation at $v_0r$ and
division by $Y_1$, with the index shifted accordingly.
Thus $TG,D$ and the Neumann correction shift on the
coefficient indices. This proves \eqref{eq:shift}.

Finally shrink the window tolerance by a factor of two from
that used for positive inputs. Replacing all zeros by a
common sufficiently small positive number preserves the
larger tolerance. Passage to the product closure proves
membership, and the ball assertion follows by the triangle
inequality.
\end{proof}

\section{Uniform geometry and the product Borel system}\label{sec:radial}
Equip $\X$ now with the sup metric on both coordinates.
Theorem~\ref{thm:main} immediately gives
\begin{equation}\label{eq:int}
          \operatorname{int}_{\X,\infty}\K=\bigcup_{p>1}\K_p .
\end{equation}
Indeed the right side has the required neighborhoods. In
the other direction, at an interior point $(\lambda,u)$,
$(\lambda,u^{1/p})$ belongs to $\K$ for $p>1$ sufficiently
close to one by uniform scalar convergence. This formula also
holds in each fixed multiplier fiber relative to the full
ratio cube, by the same proof. The zero array in every ratio
fiber is feasible: start from $1/s$ and take powers going
to infinity. In particular a common small full ratio cube
is feasible over all multipliers.

\begin{theorem}[Radial conjugacy]\label{thm:radial}
There is a shift-equivariant bijection $\X\to\K$ preserving
the multiplier coordinate which is a uniform homeomorphism
for the sup metrics and a Borel isomorphism for the product
Borel structures. On every period-$m$ fixed set it is a
homeomorphism in the ordinary topology. These parametrizations
by $J^m\times[0,1]^m$ are compatible with repetition.
\end{theorem}
\begin{proof}
Use the scalar change of variables
\[
 x_i=\frac{\log\lambda_i}{-\log u_i},\qquad
               u_i=\lambda_i^{-1/x_i},
\]
identifying zero with zero. It identifies $0\le u_i\le
1/\lambda_i$ with $0\le x_i\le1$, uniformly in $\lambda_i$,
by compactness. Write $K$ for the image of $\K$ in these
coordinates. For each $0<c<1$ the radially contracted set
$\{(\lambda,cx):(\lambda,x)\in K\}$ has a uniform sup
neighborhood in $\X$ contained in $K$, by applying
Theorem~\ref{thm:main} at $p=1/c$ and uniform continuity
of the inverse coordinate change.

On directions $d\in[0,1]^\ZZ$ with $\|d\|_\infty=1$ put
\[
             R(\lambda,d)=\max\{t\in[0,1]:(\lambda,td)\in K\}.
\]
Closedness and radial contraction give a full closed segment
on each ray. The radii have a common positive lower bound
by the neighborhood at zero. They are uniformly continuous:
for $(\lambda,d),(\lambda',d')$ closer than the margin for
$c$, the point $(\lambda',cR(\lambda,d)d')$ lies in $K$.
Thus $R(\lambda',d')\ge cR(\lambda,d)$ and conversely.
Take $c\uparrow1$.

Multiply each nonzero $x$ in the full cube by
$R(\lambda,x/\|x\|_\infty)$, fixing zero; on the image divide
by the same factor. These operations are uniformly continuous
since normalization is uniformly continuous away from zero,
and both maps have a uniform linear bound in $\|x\|_\infty$
near zero. The radius is shift invariant under simultaneous
shift, giving equivariance. Return to $u$ on the output.
For product Borel measurability, the norm is a countable
supremum and the radius superlevel sets at $t\in[0,1]$
are exactly $\{(\lambda,d):(\lambda,td)\in K\}$ in the
direction domain. This proves both Borel assertions without
assuming that sup continuity implies product measurability.
On periodic arrays both topologies agree and repetition
does not change the bilateral array.
\end{proof}

The constructed map is \emph{not} product continuous.
Take constant $\lambda_i=\beta$ and the direction of all
ones, of radius one. Change just its $n$th entry to zero.
The resulting radius is at most $\log\beta/\log(1+\beta)$.
Indeed a pair of successive ratios $u,v$ in this fiber
satisfies $u(1-\beta v)\le1-\beta u$: $1/H$ is concave by
Cauchy--Schwarz, so compare secants at three consecutive nodes,
as in \cite[Section 4]{RS}. For elements in the joint closure
with constant multipliers this follows by the same secant
inequality before taking limits: for successive multipliers
$\lambda,\lambda'$ one has
$(\lambda-1)u(1-v)\le(1-1/\lambda')(1-u)$.
Set $v=0$ and $u=\beta^{-1/R}$. The central output thus
fails to converge as $n\to\infty$. This does not exclude
other product conjugacies.

On an ergodic input law the radial factor is almost surely
constant by invariance (set it to one at the zero ratio
direction). Therefore the isomorphism on that law agrees
almost everywhere with a continuous one-symbol map, which
induces a topological conjugacy of the two supports: the
fixed positive radial factor followed by the inverse scalar
change is injective on a compact alphabet, and the image of
a support under a continuous map of compact spaces is the
support of the image law. We do not assert pointwise agreement
of the original radial map with this version on the support.

\section{Finite-state models from the inside}
\begin{theorem}\label{thm:sft}
There are increasing mixing shifts of finite type $E_n$
over finite subalphabets of $J\times[0,1]$, all contained
in $\K$, and one-symbol Borel maps $\pi_n:\K\to E_n$ commuting
with the shift such that
\[
       \sup_{u\in\K}\|\pi_n(u)-u\|_\infty\longrightarrow0 .
\]
Here $u$ denotes the whole pair of sequences. In particular
the sup Hausdorff distance tends to zero. For every invariant
product-Borel probability $\mu$ the same maps satisfy
\[
     (\pi_n)_*\mu\ \longrightarrow\ \mu\quad\text{weakly
     in the product topology},\qquad
     h_{(\pi_n)_*\mu}(\sx)\ \uparrow\ h_\mu(\sx),
\]
including infinite entropy.
\end{theorem}
\begin{proof}
First $\K$ is topologically mixing in its product topology.
For two nonempty relatively open cylinders take finite-pole models
$F,G$ in them, moving poles at zero slightly to the right
for now. The desired finite root brackets persist. By shifting
the cylinder descriptions it suffices to treat windows starting
at $0$ and $n$, respectively, with their own initial target
levels normalized to one. Prescribe their multipliers on
the disjoint windows and fill the intervening positions
arbitrarily in $J$. With $M=Y_n\ge b^n$ use
\[
                         F(s)+M G(M^2s).
\]
On fixed positive compact intervals the second term is
$O(1/M)$; evaluating at $s/M^2$ and dividing by $M$ gives
$G(s)+O(1/M)$ since $F(0)<\infty$. Thus both sets of strict
brackets hold for all large $n$. Restore a sufficiently small
pole at zero for each $n$. This proves mixing, also for
$\K_p$ since $P_p$ is a product homeomorphism onto its image.

Choose $p_n>q_n>p_{n+1}>1$ tending to one. By
Theorem~\ref{thm:main} applied to $p_n/q_n$ and uniform
continuity of $P_{1/q_n}$ on symbols, there exist $m_n$ and
$\tau_n>0$ such that any array all of whose $m_n$-words are
within strict distance $\tau_n$ of $\LL_{m_n}(\K_{p_n})$
belongs to $\K_{q_n}$. Take $\tau_n\to0$, shrinking as needed.
Choose nested finite Borel partitions of the entire alphabet
into nonempty cells of diameters tending to zero, so fine
that each cell has image diameter less than $\tau_n$ under
$P_{p_n}$. Choose a representative in every cell. Let $A_n$
contain their $P_{p_n}$ images and the preceding alphabet
$A_{n-1}$, starting with the empty alphabet at index zero.
Take $E_n$ to consist of all arrays over this finite $A_n$
passing the strict word test just stated. This is a shift
of finite type contained in $\K_{q_n}$. It contains
$E_{n-1}$ for $n>1$ since $\K_{q_{n-1}}\subseteq\K_{p_n}$.

Every point of $\K_{p_n}$ can be rounded to $A_n$ within
strict error $\tau_n$ in each symbol, by first taking the
inverse power and using the cell representative. To connect
any two allowed $m_n$-words, take their nonempty relatively
open sets of prototypes in $\K_{p_n}$ at distance less than
$\tau_n$. Mix these at any sufficiently large separation.
Keep the two prescribed finite-alphabet words at the specified
places and round the rest of the mixing point. Every window
passes the strict test against that one point. This connects
arbitrary occurring longer blocks too, by keeping just the
last and first $m_n$ symbols as interfaces and using the
finite memory condition. Shorter occurring words can be
extended first. Hence $E_n$ is mixing.

For $\pi_n$ apply the powered representative rule directly
to each input symbol. The output lies in $E_n$ by comparison
with $P_{p_n}$ of the input. The uniform error is bounded by
$\tau_n+\sup_{t\in[0,1]}|t^{p_n}-t|$, proving approximation
and weak convergence. The output symbol recovers the input
cell because the representatives have distinct images.
Thus the output entropy is exactly the dynamical entropy of
the partition $\xi_n$ by the input cell at zero, by the
finite-alphabet generator theorem. These entropies increase.
For completeness, the joins of the translates of $\xi_n$
over $[-n,n]$ increase to generate the product Borel
sigma field and have the same dynamical entropy as $\xi_n$.
For any finite measurable partition its conditional entropy
given these joins tends to zero by conditional expectation
convergence. The entropy comparison inequality
\cite[Section 10.5, Lemma 10.22]{MF} gives the required limit
by taking the supremum over finite partitions.
\end{proof}

No continuous quantizer, discrete Hamming approximation, or
effective bound on the number of states is claimed. The
constant-base case follows by choosing a singleton $J$.

\paragraph{Verification scope.}
The accompanying Lean proofs address the finite difference
identity and cleared arithmetic for jump domination, gap
separation, overlap and geometric inversion. The rational
programs include a uniform two-gap certificate for selected
parameters and finite tests with varying multipliers.
They do not prove the analytic interpolation, continuous
selection, infinite-dimensional or entropy conclusions.

\paragraph{Provenance and reproducibility.}
The mathematical arguments and text were generated primarily
by AI and checked by separate AI reviews. This is not human
peer review. The \href{https://github.com/JA20261201/MATH/tree/67bb920e8da35ee5a012d284cec676e4f9c7b0a3/publications/2027-01-03/groups/UniformInterior}{versioned verification package}
includes the underlying research draft, Lean sources, a
manifest, replay instructions and three Python checks. It
covers selected proof components and examples, not the entire
paper. The mathematical text is unchanged from that draft.

\end{document}